\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Tensor semistability from rectangular Specht lattices},
  pdfauthor={Sihan Chen}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O_K}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\C}{\mathbb C}
\newcommand{\gdet}{\operatorname{gd}}
\newcommand{\cov}{\operatorname{covol}}
\newcommand{\E}{\mathbb E}
\newcommand{\mmax}{\widehat\mu_{\max}}
\newcommand{\muar}{\widehat\mu}
\newcommand{\degar}{\widehat{\deg}_{\mathrm n}}
\newcommand{\ellK}{\ell_K}

\title{Tensor semistability from rectangular Specht lattices}
\author{Sihan Chen\\[0.35em]
  \normalsize Chongqing Bashu Science City Secondary School, Chongqing, China\\
  \normalsize \href{mailto:3565586261@qq.com}{\texttt{3565586261@qq.com}}}
\date{}

\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We prove Bost's conjecture on the additivity of maximal slopes
under Hermitian tensor products over the integers of any number
field. For a subbundle with a geometrically semistable Pl\"ucker
point, we use an invariant to detect a nonzero integral contraction
between determinant components of tensor powers. The source and
target are semistable by their symmetric group actions. We prove
that a rectangular Specht lattice with a fixed number of rows and
$a$ boxes has logarithmic covolume per rank $O(\sqrt a)$. Dividing
the slope comparison by $a$ and letting $a$ tend to infinity
yields the exact inequality.
Weighted filtrations handle the geometrically unstable case.
This argument was discovered while reconstructing Levent Alp\"oge's
proof of the Riemann hypothesis.
\end{abstract}

\section{Introduction}

Bost formulated the tensor semistability problem for Hermitian
vector bundles at Oberwolfach in 1997. Its equivalent formulations
in terms of maximal slopes, semistability, and Harder--Narasimhan
filtrations are Problems~1.3--1.5 of Bost and Chen~\cite[Sections 1.4 and
1.7]{BC}. Chen used geometric invariant theory to bound maximal
slopes of tensor products~\cite{Chen}. Andr\'e developed a
perspective based on nef Hermitian lattices~\cite{Andre}.
Bost and Chen obtained a bound
with error $\tfrac12\min\{\ell(\rk E),\ell(\rk F)\}$, where
$\ell(d)=\sum_{j=2}^d 1/j$, and proved tensor semistability when
$\rk E\,\rk F\le 9$~\cite[Theorems A and B]{BC}.
R\'emond proved tensor semistability when one of the metrized
factors admits a multiplicity-free isometric group action~\cite{Remond}.
Coulangeon proved exact additivity for further cases involving
isodual or anti-isodual lattices~\cite[Theorems 4.6 and 4.8]{Coulangeon}.

\begin{theorem}\label{thm:main}
Let $K$ be a number field and let $E,F$ be nonzero Hermitian vector
bundles on $\operatorname{Spec}\OO$. Equip $E\otimes F$ with the
Hilbert tensor product metrics at infinity. Then
\begin{equation}\label{eq:main-additivity}
 \mmax(E\otimes F)=\mmax(E)+\mmax(F).
\end{equation}
In particular the tensor product of two semistable Hermitian
vector bundles is semistable.
\end{theorem}

The main step is a slope bound for a subbundle whose Pl\"ucker
point is geometrically semistable. Proposition~\ref{prop:git}
proves this bound for any finite number of factors, answering
Bost and Chen's Problem~1.17~\cite[Section 1.11]{BC}. The integral
maps come from column alternation and duality. The James--Murphy
branching formula then reduces their slope error to an average
over standard tableaux. Section~\ref{sec:reduction} uses the
geometric bound to prove Theorem~\ref{thm:main}. The question
of finding integral tensor maps with an error sublinear in
the exponent arose during the reconstruction of the Lean
archive accompanying Alp\"oge's announcement~\cite{Alpoge}.

\section{Slope conventions and contractions}

Set $N=[K:\Q]$ and write $\ellK(T)=N^{-1}\log\#T$ for a finite
$\OO$-module $T$. All degrees and slopes are normalized by $N$.
A Hermitian lattice is a finite projective $\OO$-module with
Hermitian metrics at the embeddings of $K$, compatible with
complex conjugation. For a Hermitian line $M$ and any
$0\ne v\in M$, its normalized degree is
\[
 \degar(M)=\ellK(M/\OO v)-\frac{1}{N}\sum_\sigma\log\|v\|_\sigma.
\]
The sum runs over all embeddings, so a complex conjugate pair
contributes twice. The product formula gives independence of $v$.
The degree of a lattice is the degree of its determinant
line with the determinant metric, and its slope is that
degree divided by its rank. The maximal slope is the
maximum of the slopes of nonzero saturated sublattices
with induced metrics. Semistability means $\mmax(M)=\muar(M)$.
An exact sequence of lattices with subspace and quotient
metrics has additive degree. Indeed, its determinant
isomorphism is integral and is an isometry by orthogonal
splitting at each embedding. In particular, a nonzero
quotient of a semistable lattice has slope at least that
of the lattice. The determinant identities also give
$\muar(A^\vee)=-\muar(A)$ and
$\muar(A\otimes B)=\muar(A)+\muar(B)$ for the Hilbert tensor
product.

\begin{lemma}\label{lem:contractions}
Let $f:A\to B$ be an $\OO$-linear map of Hermitian lattices
of positive generic rank with operator norm at most one at
every embedding. Give $Q=A/\ker f$ the quotient metrics,
and let $I\subset B$ be the saturation of $f(A)$.
Then $\muar(Q)\le\muar(I)$. Consequently, if $A$ and $B$
are semistable, then $\muar(A)\le\muar(B)$. If $f$ is
generically injective, then $\muar(A)\le\mmax(B)$.
\end{lemma}
\begin{proof}
The kernel is saturated. The induced map $\bar f:Q\to I$
is contractive by taking the infimum of the norms of the
lifts in $A$ of each element of $Q$. Put $s=\rk Q=\rk I$.
At each finite prime of $\OO$, the elementary divisors
of the full-rank inclusion $\bar f(Q)\subset I$ give
the same length for $I/f(A)$ and
$\det I/(\Lambda^s\bar f)(\det Q)$. The line degree formula
therefore gives
\begin{equation}\label{eq:degree-contraction}
 \degar(Q)
 =\degar(I)-\ellK(I/f(A))
   +\frac1N\sum_\sigma\log\|\Lambda^s\bar f_\sigma\|
 \le \degar(I).
\end{equation}
Here the determinant operator norm is the product of the
singular values of $\bar f_\sigma$ and is at most one.
The slope inequalities now follow from the quotient and
sublattice definitions.
\end{proof}

We will use the uniqueness of the Harder--Narasimhan
filtration~\cite[Section 1.3]{BC}. In particular, a group of
lattice isometries acting irreducibly on the generic fiber
forces semistability. The first nonzero sublattice in the
filtration is preserved by all these isometries, so
irreducibility makes it the entire lattice. This is the
symmetry argument used in~\cite[Section 1.8]{BC}.

\section{The covolume of the rectangular Specht lattice}

For a partition $\lambda$ of $a$, let $M^\lambda_\Z$ be the
permutation lattice of row tabloids with its orthonormal tabloid
basis. Let $S^\lambda_\Z\subset M^\lambda_\Z$ be the span of
polytabloids, with the induced Euclidean norm. Write $f^\lambda$
for the number of standard tableaux and $\gdet(\lambda)$ for
the Gram determinant of the standard polytabloid basis of
$S^\lambda_\Z$~\cite[pp.~29--33]{James}. Thus $\rk S^\lambda_\Z=f^\lambda$ and
$\cov(S^\lambda_\Z)=\gdet(\lambda)^{1/2}$.

\begin{lemma}\label{lem:gram}
Fix $d\ge1$ and let $R=(k^d)$ denote a rectangle of $d$ rows
and $k\ge1$ columns. With $a=dk$,
\[
 0\le \gamma_{d,k}:=
 \frac{\log\gdet(R)}{2f^R}\le C_d\sqrt a
\]
for a constant $C_d$ depending only on $d$. If $d\ge2$,
then also $\gamma_{d,k}\ge c_d\sqrt a$ for some $c_d>0$.
\end{lemma}
\begin{proof}
For $d=1$, the single polytabloid is a unit vector and
$\gamma_{1,k}=0$. Suppose $d\ge2$. For a partition $\lambda$
with at most $d$ rows, pad it with zeros and put
$x_i(\lambda)=\lambda_i+d-i$. If $b=(j,\lambda_j)$ is a
removable box, the James--Murphy branching scalar is
\begin{equation}\label{eq:branch-scalar}
 c(\lambda,b)=\prod_{i<j}
 \frac{x_i(\lambda)-x_j(\lambda)+1}
      {x_i(\lambda)-x_j(\lambda)}.
\end{equation}
The factor at row $i<j$ in \cite{JM} is
$h_{i,\lambda_j}/(h_{i,\lambda_j}-1)$, in the notation of
\cite[Section 3, equation (1)]{RHansen}. The column of $b$
has height $j$, so $h_{i,\lambda_j}=\lambda_i-\lambda_j+j-i+1$.
Order the standard polytabloids by the row of the largest
entry. The quotient at the row of $b$ identifies with
$S^{\lambda-b}_\Z$ by deleting that entry. Under this
identification the quotient inner product is
$c(\lambda,b)$ times the tabloid inner product for
$\lambda-b$. Appendix~\ref{app:branch} derives the quotient
normalization directly. Orthogonally projecting each block
of the ordered basis off the preceding blocks changes it by a
block triangular matrix of determinant one. Thus
\begin{equation}\label{eq:gram-recurrence}
 \gdet(\lambda)
  =\prod_{b\ {\rm removable}}
    \gdet(\lambda-b)c(\lambda,b)^{f^{\lambda-b}}.
\end{equation}
In a uniform standard tableau of fixed shape $\lambda$,
the probability that the largest entry is in $b$ is
$f^{\lambda-b}/f^\lambda$. Given this box, the remaining
tableau is uniform of shape $\lambda-b$. Taking the
logarithm in \eqref{eq:gram-recurrence}, dividing by
$f^\lambda$, and iterating from $R$ to the empty diagram
therefore gives
\begin{equation}\label{eq:gram-path}
 \frac{\log\gdet(R)}{f^R}
 =\sum_{t=1}^a \E\log c(\lambda(t),b_t).
\end{equation}
Here $\lambda(t)$ is the shape of the entries $1,\ldots,t$
in a uniform standard tableau of shape $R$, and
$b_t=\lambda(t)\setminus\lambda(t-1)$. Every term is
nonnegative. The inequality $\log(1+u)\le u$ for $u\ge0$
gives the bound
\begin{equation}\label{eq:gap-bound}
 \log c(\lambda,b)\le \sum_{1\le i<j\le d}\frac1{x_i-x_j}
\end{equation}
at a shape with coordinates $x_i$.

To bound the terms in \eqref{eq:gap-bound}, put
$D=\binom d2$, $L=k+d-1$ and
$\Delta(x)=\prod_{i<j}(x_i-x_j)$. Each initial tableau of
shape $\lambda$ can be joined to every standard filling
of the skew complement with labels $t+1,\ldots,a$, since
all cross-boundary comparisons then hold. Rotating the
complement by $180$ degrees and replacing each label $q$
by $a+1-q$ gives a tableau of the ordinary partition
$\lambda^c=(k-\lambda_d,\ldots,k-\lambda_1)$. Hence the
shape probability is $f^\lambda f^{\lambda^c}/f^R$.
This is the rectangle version of the counting identity in
\cite[Section 2.1, equation (7)]{PR} for squares.
The hook length formula~\cite{FRT} in Vandermonde form gives
\[
 f^\lambda=\frac{t!\Delta(x)}{\prod_i x_i!},\qquad
 f^{\lambda^c}=\frac{(a-t)!\Delta(x)}{\prod_i(L-x_i)!}.
\]
In the second formula the coordinates are
$x_i(\lambda^c)=L-x_{d+1-i}(\lambda)$, so the Vandermonde
is unchanged. At $\lambda=R$, the Vandermonde equals
$\Delta_0=\prod_{i<j}(j-i)$.
Let $X_i$ be the counts of each of $d$ colors when $t+D$
objects are sampled uniformly without replacement from
$d$ piles of $L$ objects, one color per pile. Their joint
mass function is
\[
 H_t(x)=\frac{\prod_i\binom L{x_i}}{\binom{a+2D}{t+D}}.
\]
Since $dL=a+2D$, substituting the factorial formulas into
$f^\lambda f^{\lambda^c}/f^R$ gives
\begin{equation}\label{eq:shape-law}
 \mathbb P(x(\lambda(t))=x)
 = A_{d,k,t}\Delta(x)^2H_t(x),\qquad
 A_{d,k,t}=
 \frac{\binom{a+2D}{t+D}}{\binom a t\,\Delta_0}
 \prod_{i=1}^d\frac{(k+d-i)!}{L!},
\end{equation}
on the strictly decreasing integer tuples $x$ in $[0,L]$
with $\sum_i x_i=t+D$. Indeed, every such tuple corresponds
to a partition in the rectangle by subtracting $d-i$ from
coordinate $i$. We keep the fixed order of the coordinates
and use $H_t$ as a probability on all count tuples.

Put $s=1+\min(t,a-t)$. The factorial product in
\eqref{eq:shape-law} is a product of $D$ reciprocal
integers, each at most $1/k$. The binomial ratio is
\[
 \frac{\prod_{\ell=1}^{2D}(a+\ell)}
      {\prod_{\ell=1}^{D}(t+\ell)(a-t+\ell)}.
\]
Each pair $(t+\ell)(a-t+\ell)$ in the denominator is
at least $sa/2$. The numerator is $O_d(a^{2D})$ and
$a/k=d$. Consequently there is a constant $C_d'$ such
that $A_{d,k,t}\le C_d's^{-D}$ for every $t$, including
the two endpoints.

Let $M_t(X)=\max_i|X_i-(t+D)/d|$. The sample or its
complement, whichever has size $m=\min(t,a-t)+D$, has
the same absolute centered counts. For the count $Y$ of
one color in this smaller sample we have
\[
 \E e^{\theta Y}\le (1-1/d+e^\theta/d)^m.
\]
The expectation on the left is the average of products
of $m$ distinct population weights, with weight $e^\theta$
for that color and $1$ for the others. Maclaurin's
inequality bounds it by the $m$-th power of the mean
weight. This is also Hoeffding's sampling comparison
\cite[Theorem 4]{Hoeffding}. The second derivative of the
logarithm of the one-trial moment is a tilted Bernoulli
variance, at most $1/4$. Subtracting its linear term at
zero gives $\E e^{\theta(Y-m/d)}\le e^{m\theta^2/8}$.
Using both signs of $\theta$ and optimizing yields
$\mathbb P(|Y-m/d|\ge u)\le2e^{-2u^2/m}$.
A union bound and the layer-cake formula yield, for each
$p>0$,
\begin{equation}\label{eq:count-moment}
 \E_{H_t} M_t(X)^p
 \le 2dp\int_0^\infty u^{p-1}e^{-2u^2/m}\,du
 \le C_{d,p}s^{p/2}.
\end{equation}
Here $m\ge1$ since $d\ge2$.

For $i<j$, cancel a factor $x_i-x_j$ from $\Delta(x)^2$.
Each of the $2D-1$ remaining factors on a decreasing
tuple is at most $2M_t(x)$. Equations
\eqref{eq:shape-law} and \eqref{eq:count-moment} give
\[
 \E\frac1{x_i(\lambda(t))-x_j(\lambda(t))}
 \le C_d' s^{-D}\E_{H_t}(2M_t(X))^{2D-1}
 \le C_d''s^{-1/2}.
\]
In the first bound we extended the sum to all count
tuples after replacing the remaining factors by
$(2M_t)^{2D-1}$. Summing through \eqref{eq:gap-bound}
and \eqref{eq:gram-path} yields $O_d(\sqrt a)$, since
each value of $\min(t,a-t)$ occurs at most twice.

For the lower bound, \eqref{eq:shape-law} and
\eqref{eq:count-moment} with $p=2D+2$ give
$\E M_t(x(\lambda(t)))^2\le C_ds$ for a constant $C_d$.
By Markov's inequality the expected number of steps
with $M_t(x(\lambda(t)))>B_d\sqrt a$ is at most $C_da/B_d^2$.
Choose $B_d\ge1$ large enough that this is at most
$(a-k)/2=(1-1/d)a/2$. Each tableau has $a-k$ steps
in rows $j>1$. At each such step with
$M_t(x(\lambda(t)))\le B_d\sqrt a$, the factor with $i=1$
gives
\[
 \log c(\lambda(t),b_t)\ge
 \log\bigl(1+(2B_d\sqrt a)^{-1}\bigr)
 \ge (4B_d\sqrt a)^{-1}.
\]
The expected number of these steps is at least $(a-k)/2$.
Substitution in \eqref{eq:gram-path} proves the lower bound.
\end{proof}

For example, the two standard polytabloids of shape $(2,2)$
have squared norms $4$ and inner product $2$. Their Gram
determinant is $12$, also obtained from \eqref{eq:gram-recurrence}
as $\gdet(2,1)\cdot 2^2=3\cdot 2^2$.

\paragraph{Relation to meander determinants.}
The exact rectangular path product also follows from Di Francesco's
$SU(N)$ meander determinant at $N=d$, $n=k$ and
$\beta=2$~\cite[Sections 4.3 and 4.5]{DiFrancesco}.
In that specialization $\mu_m(2)=m/(m+1)$. Write $x(t)=x(\lambda(t))$.
For a step $t$ in row $j$, the inverse square of the edge weight
in~\cite[equation (4.35)]{DiFrancesco} is
\[
 w_t^{-2}=
 \prod_{i<j}\frac{x_i(t)-x_j(t)+1}{x_i(t)-x_j(t)}
 \prod_{\ell>j}\frac{x_j(t-1)-x_\ell(t-1)+1}
                    {x_j(t-1)-x_\ell(t-1)}.
\]
Rotating a rectangular tableau by $180^\circ$ and replacing each
label $q$ by $a+1-q$ gives another standard tableau. Its row
$d+1-j$ step at time $a+1-t$ has first product equal to the second
product of the original step. Thus over all tableaux and steps the
two products contribute equally. Equations (4.31) and (4.36)
of~\cite{DiFrancesco} multiply the inverse edge weights over all
paths. After taking the logarithm and dividing by $f^R$, the
result is the right-hand side of \eqref{eq:gram-path}.

For $d=2$, the determinant is $D_k(2)$ in the notation of Di Francesco,
Golinelli and Guitter~\cite[equations (5.6) and (6.82)]{DFGG}.
They obtain $\log D_k(2)\sim f^{(k^2)}\sqrt{\pi k}$, since their
Catalan number $c_k$ is $f^{(k^2)}$. In the normalization of
Lemma~\ref{lem:gram} this gives
\[
 \gamma_{2,k}\sim \tfrac12\sqrt{\pi k}\qquad (k\to\infty).
\]
The upper bound for arbitrary fixed $d$ in Lemma~\ref{lem:gram}
is used in the slope comparison below.

\section{Integral determinant components}

Let $W$ be a Hermitian lattice of rank $d$, and let
$a$ be a positive multiple of $d$. Set $k=a/d$ and define
\[
 \mathcal B_a(W)=(\det W)^{\otimes k}\otimes_\Z S^{(k^d)}_\Z.
\]
The tensor power of the determinant line is taken over $\OO$.
On an open set where $W$ has a basis $w_1,\ldots,w_d$,
write $\delta=w_1\wedge\cdots\wedge w_d$. Send a row
tabloid to the tensor word that has $w_i$ in the positions
labelled by the entries in row $i$. This is an injective
map of free lattices on the tabloid basis and commutes with
permutations of the labels. For a standard tableau $T$,
send $\delta^{\otimes k}\otimes e_T$ to the image of its
polytabloid $e_T$ under this map. Equivalently, place the tensor
\[
 \operatorname{Alt}(w_1,\ldots,w_d)
 =\sum_{\pi\in\mathfrak S_d}\operatorname{sgn}(\pi)\,
    w_{\pi(1)}\otimes\cdots\otimes w_{\pi(d)}
\]
in each of the $k$ columns, using the positions labelled
by $T$ from top to bottom. Under a basis change $g$, this
alternating tensor changes by $\det g$, as does $\delta$.
The local maps thus glue to an $\OO$-linear injection
$j_W:\mathcal B_a(W)\to W^{\otimes a}$, equivariant for
place permutations by $\mathfrak S_a$. The construction
uses local bases of a projective module, so it applies
to nonfree $W$.

At an embedding $\sigma$, we may use an orthonormal basis
of $W_\sigma$. Then $\|\delta\|_\sigma=1$ and the words
corresponding to the tabloids are orthonormal. Thus $j_W$
is an isometric embedding for the product of the determinant
and Specht metrics on $\mathcal B_a(W)$. Its slope is
\begin{equation}\label{eq:specht-slope}
 \muar(\mathcal B_a(W))=a\muar(W)-\gamma_{d,a/d}.
\end{equation}
Indeed, the line contributes degree $k\degar W=a\muar(W)$
to the slope, and the determinant norm of a standard
polytabloid basis of the Specht factor is
$\gdet((k^d))^{1/2}$ at every embedding. That basis is
integral after tensoring with $\OO$ and contributes
$-\gamma_{d,k}$ to the normalized slope.

Over any algebraic closure of $K$, Schur--Weyl duality
\cite[Lectures 4 and 6]{FH} gives the decomposition of
$W^{\otimes a}$ into $\GL(W)$-modules of
highest weights $\lambda$ with multiplicity spaces
$S^\lambda$. The only weight with $\SL(W)$
invariants is $(k^d)$, whose highest weight module is
$(\det W)^{\otimes k}$. The image of $j_W$ consists of
invariants by column alternation and has the dimension
of this entire summand. Thus, over $\overline K$,
\[
 j_W\bigl(\mathcal B_a(W)_{\overline K}\bigr)
   =\bigl(W_{\overline K}^{\otimes a}\bigr)^{\SL(W_{\overline K})}.
\]
The identity of generic spaces will be used to detect a
nonzero integral map.

The symmetric group preserves the integral Specht lattice
and its tabloid form. In characteristic zero, its action
on the generic Specht module and its dual is absolutely
irreducible~\cite{James}. It follows that $\mathcal B_a(W)$
and its dual are semistable for every $W$. A tensor
product of several such components or their duals also
has an irreducible action, using a separate copy of
$\mathfrak S_a$ on each factor. Indeed, after extending to
$\overline K$, the endomorphism algebra of the external
tensor representation that commutes with the product
group is the tensor product of the commuting endomorphism
algebras of the factors. Those algebras are one-dimensional,
and complete reducibility gives irreducibility.

\section{The contraction and the slope inequality}

\begin{proposition}\label{prop:git}
Let $E_1,\ldots,E_s$ be Hermitian lattices of positive rank
and let $V$ be a nonzero sublattice of $\bigotimes_{i=1}^s E_i$
with the induced metrics. Suppose that the Pl\"ucker point
of $V_K$ is geometrically semistable for $\prod_{i=1}^s
\SL(E_{i,K})$ with the usual projective linearization. Then
\[
 \muar(V)\le\sum_{i=1}^s\muar(E_i).
\]
\end{proposition}
\begin{proof}
Put $X=\bigotimes_i E_i$, let $u:V\hookrightarrow X$ be
the inclusion, and write $r=\rk V$ and $d_i=\rk E_i$.
Choose $\omega\in\det V_K\setminus\{0\}$. The
invariant-polynomial criterion for projective semistability
\cite[Chapter 2]{MFK} gives a homogeneous invariant $J$
of positive degree on $\Lambda^r X_{\overline K}$, with
$J((\Lambda^r u)(\omega))\ne0$. The polynomial
\[
 P(T)=J\big((\Lambda^r T)(\omega)\big),\qquad
 T\in\operatorname{Hom}_{\overline K}(V_{\overline K},X_{\overline K}),
\]
is homogeneous of degree $e=r\deg J>0$. It is invariant
under $\prod_i\SL(E_{i,\overline K})$ by invariance of $J$.
It is invariant under $\SL(V_{\overline K})$ acting by
precomposition with the inverse because this group fixes
$\omega$. In particular, $P(u)\ne0$.

Take $a$ to be any positive common multiple of
$e,r,d_1,\ldots,d_s$. In characteristic zero the symmetric
multilinear form obtained by polarizing $P^{a/e}$ is
equivariant with respect to linear changes of variables.
It gives an invariant tensor
\[
 p_a\in
 \left(\bigotimes_{i=1}^s(E^\vee_{i,\overline K})^{\otimes a}\right)
     \otimes V_{\overline K}^{\otimes a},
 \qquad
 \langle p_a,u^{\otimes a}\rangle=P(u)^{a/e}.
\]
Each special linear group acts on its own tensor factor,
so the full invariant space is the tensor product of the
invariant subspaces in the displayed factors. To see this,
take invariants one group at a time, using a basis of the
factors on which that group acts trivially. The generic
image formula for $j_W$ therefore identifies $p_a$ with
an element of
$\bigotimes_i\mathcal B_a(E_i^\vee)_{\overline K}
 \otimes\mathcal B_a(V)_{\overline K}$.

The map of lattices used for the slope comparison is
\begin{equation}\label{eq:contraction}
 \Phi_a\colon\mathcal B_a(V)
 \xrightarrow{\,j_V\,} V^{\otimes a}
 \xrightarrow{\,u^{\otimes a}\,} \bigotimes_i E_i^{\otimes a}
 \xrightarrow{\,\bigotimes_i j_{E_i^\vee}^{\vee}\,}
 \bigotimes_i\mathcal B_a(E_i^\vee)^\vee .
\end{equation}
The middle arrow includes the integral, isometric shuffle
of tensor factors. The notation $j_{E_i^\vee}^{\vee}$
indicates the $\OO$-linear dual of $j_{E_i^\vee}$, under
the identification $\big((E_i^\vee)^{\otimes a}\big)^\vee
\simeq E_i^{\otimes a}$ by the slotwise pairing. In
particular, all arrows are integral. At infinity the first
two are isometries onto their images, and the last arrow
is contractive, since each dual of an isometric embedding
is contractive and the Hilbert tensor product preserves
operator norm bounds.

For $v\in\mathcal B_a(V)_{\overline K}$ and
$b_i\in\mathcal B_a(E_i^\vee)_{\overline K}$ the evaluation is
\[
 \Phi_a(v)\bigl(\textstyle\bigotimes_i b_i\bigr)
 =
 \left\langle
   \textstyle\bigotimes_i j_{E_i^\vee}(b_i),\,
   u^{\otimes a}j_V(v)
 \right\rangle .
\]
By linearity this expresses $\langle p_a,u^{\otimes a}\rangle$
as a sum of evaluations of $\Phi_a$ after base change.
Its nonzero value proves that $\Phi_a$ has positive
generic rank. All coefficients used in polarizing $P^{a/e}$
occur in this test over $\overline K$. The lattice map
$\Phi_a$ itself is the displayed composite over $\OO$.

Both ends of $\Phi_a$ are semistable by their isometric
actions. Lemma~\ref{lem:contractions} and
\eqref{eq:specht-slope} give
\[
 a\muar(V)-\gamma_{r,a/r}
 \le a\sum_{i=1}^s\muar(E_i)+\sum_{i=1}^s\gamma_{d_i,a/d_i}.
\]
The ranks $r,d_1,\ldots,d_s$ are fixed. Thus the total
error is $O(\sqrt a)$ by Lemma~\ref{lem:gram}. Dividing by
$a$ and taking the limit along the chosen common multiples
proves the proposition.
\end{proof}

\section{Reduction by weighted flags}\label{sec:reduction}

We follow the weighted filtration method of
Bost and Chen~\cite[Proposition 7.4]{BC}, using the minimum
Pl\"ucker weight for the product of the special linear
groups. The optimization below allows either one of the
two flags to be trivial.

Let $M$ carry a decreasing flag by saturated sublattices
$M_{\ge\lambda}$ with graded pieces $M_\lambda$ equipped
with quotient metrics. Write $M_{>\lambda}$ for the next
smaller sublattice in the flag. A contractive, generically
injective lattice map $g:U\to M$ induces a flag
$U_{\ge\lambda}=g^{-1}(M_{\ge\lambda})$. Its sublattices
are saturated because the corresponding quotients of $M$
are torsion-free. On graded pieces the map $U_\lambda\to
M_\lambda$ is injective and contractive. At each embedding,
for $u\in U_{\ge\lambda,\sigma}$,
\[
 \inf_{z\in M_{>\lambda,\sigma}}\|g(u)-z\|
 \le \inf_{v\in U_{>\lambda,\sigma}}\|g(u-v)\|
 \le \inf_{v\in U_{>\lambda,\sigma}}\|u-v\|.
\]
By additivity of degree and Lemma~\ref{lem:contractions},
\begin{equation}\label{eq:filtered-degree}
 \degar(U)\le\sum_{\lambda}\rk(U_\lambda)\mmax(M_\lambda),
\end{equation}
where the sum is over nonzero pieces of $U$. In
particular, an orthogonal direct sum of semistable
lattices of one slope is semistable, by applying
\eqref{eq:filtered-degree} to the flag of partial sums.

For weighted flags of $E$ and $F$, denote their graded pieces
by $E_\alpha$ and $F_\beta$. The tensor flag on $X=E\otimes F$
is defined by
\[
 X_{\ge\gamma}=\sum_{\alpha+\beta\ge\gamma}
                  E_{\ge\alpha}\otimes F_{\ge\beta}.
\]
Locally at a finite prime, saturated flags split into direct
sums of free modules because their quotients are projective.
Thus the $X_{\ge\gamma}$ are saturated, and the natural
map from $\bigoplus_{\alpha+\beta=\gamma}E_\alpha\otimes
F_\beta$ to $X_\gamma$ is an integral isomorphism.
At infinity choose the orthogonal splittings of the
flags. Their Hilbert tensor decompositions show that the
isomorphism is an isometry for the direct sum metrics.

On extending the number field, normalized degrees and
maximal slopes are preserved~\cite[Proposition 1.2]{BC}.
For a Galois extension, uniqueness makes the generic first
Harder--Narasimhan subspace of the pullback Galois invariant.
It descends to a subspace over $K$, and its saturated lattice
is the pullback of the saturation over $K$, because the
quotient is projective. With normalized degrees this gives
the equality of maximal slopes in the Galois case. For a
general finite extension, pullback cannot decrease maximal
slope, and applying the Galois case to a Galois closure
gives the reverse inequality.

For bases $e_i$ of $E_K$ and $f_j$ of $F_K$ with real
weights $x_i,y_j$, the weight of $e_i\otimes f_j$ is
$x_i+y_j$. For $w\ne0$ on the Pl\"ucker line of $V_K$,
let $w_V(x,y)$ be $1/r$ times the minimum weight of a
nonzero coordinate of $w$ in the exterior basis, where
$r=\rk V$ and each coordinate has the sum of its $r$
tensor basis weights. In a basis of $V_K$ adapted to
the induced decreasing filtration, the leading vectors of
each weight in the corresponding graded piece of $X_K$
are independent. Their exterior product over all weights
is nonzero and occurs at the sum of their weights. All
other terms use higher weights. Consequently
\begin{equation}\label{eq:mean-weight}
 w_V(x,y)=\frac1r\sum_\gamma \gamma\,\dim_K V_{\gamma,K},
\end{equation}
where $V_{\gamma,K}$ are the induced generic graded pieces.
In particular, $w_V$ depends only on the two weighted flags.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First suppose $E,F$ are semistable. We rescale all the
norms of each factor by the exponential of its slope,
so both slopes become zero. This shifts the slopes of all
tensor sublattices by the same constant. We prove that
$E\otimes F$ is semistable by induction on $n+m$, where
$n=\rk E$ and $m=\rk F$, simultaneously for all number
fields. If either rank is one, tensoring by the corresponding
Hermitian line shifts all slopes by its degree. Let
$V\subseteq E\otimes F$ be any nonzero saturated sublattice.
If its Pl\"ucker point is geometrically semistable,
Proposition~\ref{prop:git} gives $\muar(V)\le0$.

Suppose the point is geometrically unstable. By the
Hilbert--Mumford criterion~\cite[Chapter 2]{MFK}, a
one-parameter subgroup of $\SL(E_{\overline K})\times
\SL(F_{\overline K})$ sends $w$ to zero in the limit
at the origin. Its eigenbases over $\overline K$ give
integer weights $(x,y)$, with $\sum_i x_i=\sum_j y_j=0$,
for which every nonzero Pl\"ucker coordinate has positive
weight. Thus $w_V(x,y)>0$. We maximize $w_V$ over all
bases over $\overline K$ and all centered real weights of
unit norm, using
\[
 \|(x,y)\|^2=\frac1n\sum_i x_i^2+\frac1m\sum_j y_j^2.
\]
The set of supports of the Pl\"ucker coordinates realized
by such bases is finite. For each support the objective is
the minimum of finitely many linear forms divided by $r$.
It attains its maximum on the centered unit sphere.
Choose bases realizing a maximizing support, pass to a
finite extension containing their coefficients, and take
the saturated lattices in the two flags. By scalar
extension invariance it suffices to work over this field.
Write $c=w_V(x,y)>0$ at the maximum and let $E_\alpha,
F_\beta$ be the graded pieces for the first weights
$\alpha,\beta$. At least one of the flags is nontrivial
because the weights are centered and have unit norm.

In each graded piece choose a basis adapted to its
Harder--Narasimhan flag and lift these bases to the two
original spaces. Their first weights give the same
$w_V(x,y)$ by \eqref{eq:mean-weight}. Assign each basis
vector its secondary weight $p_i$ or $q_j$, the
Harder--Narasimhan slope of its layer. Then $\sum_i p_i
=\sum_\alpha\degar(E_\alpha)=\degar(E)=0$, and
$\sum_jq_j=0$ as well. For the inner product
corresponding to the chosen norm,
\begin{equation}\label{eq:inner-product}
 \langle(x,y),(p,q)\rangle
  =\frac1n\sum_\alpha \alpha\,\degar(E_\alpha)
   +\frac1m\sum_\beta \beta\,\degar(F_\beta)\le0 .
\end{equation}
In fact, for decreasing distinct $\alpha_1,\ldots,\alpha_l$,
the first sum before division by $n$ equals
\[
 \alpha_l\degar(E)+
 \sum_{h<l}(\alpha_h-\alpha_{h+1})\degar(E_{\ge\alpha_h}).
\]
The total degree is zero and all prefix degrees are
nonpositive by semistability. The same reasoning applies to $F$.

We refine the first tensor flag as follows. At each
$\gamma$, let $V_\gamma$ be the lattice quotient for the
flag on $V$ induced from $X_{\ge\gamma}$. Its map to
$X_\gamma$ is an integral contraction. On $X_\gamma$,
take the direct sum of the tensor filtrations from
the Harder--Narasimhan flags of $E_\alpha$ and $F_\beta$
for $\alpha+\beta=\gamma$. The secondary weights are
the sums $\eta$ of the slopes of their layers. Filter
$V_\gamma$ by pulling this flag back, and write
$V_{\gamma,\eta}$ for the subquotients. The tensor
flag calculation gives the ambient grade at $(\gamma,\eta)$
as the orthogonal direct sum of the tensors of corresponding
Harder--Narasimhan layers.

In the lifted bases on $E_K,F_K$, the pairs of weights
of the tensor basis vectors are $(\gamma,\eta)=
(x_i+y_j,p_i+q_j)$. For small positive $\epsilon$, their
ordering by $\gamma+\epsilon\eta$ is precisely the
lexicographic ordering of these pairs. Thus on $V_K$ the
induced filtration for the perturbed weights first takes
the $\gamma$-graded pieces and then their $\eta$-graded
pieces. In particular, \eqref{eq:mean-weight} gives
\[
 w_V(x+\epsilon p,y+\epsilon q)=c+\epsilon b,\qquad
 b=\frac1r\sum_{\gamma,\eta}\eta\,\rk V_{\gamma,\eta}.
\]
After normalizing the perturbed weights to unit norm,
maximality gives $(c+\epsilon b)/
\|(x+\epsilon p,y+\epsilon q)\|\le c$.
Taking the right derivative at zero yields
$b\le c\langle(x,y),(p,q)\rangle\le0$, by
\eqref{eq:inner-product}.

Every tensor in an ambient grade at $(\gamma,\eta)$
has semistable factors and smaller total rank than
$n+m$, since at least one first flag is nontrivial.
The induction hypothesis gives semistability of each
such tensor with slope $\eta$. The whole ambient grade
is then semistable of slope $\eta$ by the direct sum
case of \eqref{eq:filtered-degree}. Applying
\eqref{eq:filtered-degree} to each map $V_\gamma\to X_\gamma$
with the secondary flag, and adding over $\gamma$,
gives
\[
 \degar(V)=\sum_\gamma\degar(V_\gamma)
 \le\sum_{\gamma,\eta}\eta\,\rk V_{\gamma,\eta}
 =rb\le0.
\]
This completes the induction for semistable factors.

For arbitrary $E,F$, filter them by their
Harder--Narasimhan flags. The induced tensor
filtration has subquotients that are orthogonal
direct sums of tensors of semistable layers.
By the result just proved each subquotient is
semistable of slope equal to its weight, the sum of
the two corresponding slopes. Grouping all equal weights
into one grade gives strictly decreasing slopes and hence
the Harder--Narasimhan filtration of $E\otimes F$.
Its first weight is $\mmax(E)+\mmax(F)$, which proves
\eqref{eq:main-additivity}.
\end{proof}

\section{Hermitian norm families over \texorpdfstring{$\overline\Q$}{the algebraic closure of Q}}

Equation~\eqref{eq:main-additivity} also holds for Hermitian
norm families in the sense of \cite[Section 2]{BC}.
By \cite[Remark 2.1]{BC}, each such family has approximating
pure models on finite extensions. We work on a common
field of definition for the two approximants and the two
original families, and take the same Hermitian metrics at
the infinite places for a family and its approximant.

To justify the limiting argument, let $\delta_v$ be a
bound for the absolute log ratio of two norms at $v$.
This bound also applies to each restriction, and its
rank-$r$ determinant norms have log ratio bounded by
$r\delta_v$. At infinity this follows from the eigenvalues
of one Hermitian metric relative to the other. At finite
places the determinant norm is the quotient of the
injective tensor power norm~\cite[Section 2.1.5]{BC},
so the comparison follows by taking the tensor power
and then the quotient. Consequently every subspace
slope changes by at most the normalized distance
\[
 \sum_{v\in\Sigma_K}\frac{[K_v:\Q_v]}{[K:\Q]}\,\delta_v ,
\]
with $\Q_v$ denoting the completion below $v$. The bound
is unchanged on further finite extensions and is uniform
over all subspaces defined over $\overline\Q$. It thus
applies to the maximal slope. For tensor products the
local log ratio is bounded by the sum of the factor
bounds, by the Hilbert norm at infinity and the injective
tensor norm at finite places. For the latter, the operator
norm description on $\operatorname{Hom}(E^\vee,F)$ gives
the sum directly from the two norm comparisons.
Pure models correspond to Hermitian lattices, whose
normalized maximal slopes are preserved by base change.
Applying Theorem~\ref{thm:main} to the approximating pure
models and taking the limit proves the stated equality.

\appendix
\section{The normalization in Gram branching}\label{app:branch}

Let $W=\C^d$ have its standard orthonormal basis $e_1,\ldots,e_d$.
Identify tabloids of shape $\lambda$ with the tensor
words of weight $\lambda$ in $W^{\otimes a}$. A column of
height $h$ in a polytabloid is the alternation of
$e_1,\ldots,e_h$. The raising operators kill this
alternating tensor. Acting on all columns shows that
the polytabloids are highest weight vectors of weight
$\lambda$. Schur--Weyl duality gives dimension $f^\lambda$
for this highest weight space, so the standard
polytabloids span it.

Let $D_j$ be contraction against the $j$th basis vector
in the last slot. For a standard tableau $t$ with $a$
in a removable box in row $j$, $D_j(e_t)=e_{t\setminus a}$.
Indeed, the permutations of the column that fix $a$
leave exactly the column alternation of the smaller
tableau. All terms in $e_t$ have last slot in rows at
most $j$, since the column of $a$ has height $j$.
Let $U_{\le j}$ be the span of the standard polytabloids
with $a$ in rows at most $j$. It is the intersection of
the Specht space with the tensors supported in these last
slots. To see equality, take a nonzero linear combination
and let $h$ be the largest row of $a$ among its nonzero
coefficients. Applying $D_h$ to the combination gives a
nonzero linear combination of distinct standard
polytabloids of weight $\lambda-\epsilon_h$, using the
deletion identity. Hence a vector supported in last
slots at most $j$ lies in $U_{\le j}$. This description
makes $U_{\le j}$ invariant under $\mathfrak S_{a-1}$.
The deletion identity on the integral basis identifies
the integral quotient at row $j$ with $S^\mu_\Z$ for
$\mu=\lambda-\epsilon_j$. Here $\epsilon_j$ is the
$j$th coordinate vector.

For the first $a-1$ slots, the orthogonal Schur--Weyl
summand of type $S^\mu$ is $S^\mu\otimes V_\mu$, where
$V_\mu$ is the irreducible $\GL_d$ module of highest weight
$\mu$. Use the tabloid form on $S^\mu$ and choose the
unitary invariant form on $V_\mu$ so that this
decomposition is isometric. In this summand the
highest weight space of weight $\mu$ is $S^\mu\otimes v$
for a unit highest weight vector $v$. With the last slot
included, the branching summand for deletion of $b$ is
$S^\mu$ tensored with the highest weight line of weight
$\lambda$ in $V_\mu\otimes W$. This line has multiplicity
one by the one-box Pieri rule~\cite[Section 6.1,
equation (6.8)]{FH}. The pieces of the orthogonal
branching filtration have distinct $\mathfrak S_{a-1}$
types, so this summand is the orthogonal representative
of the quotient for $b$.

Write $h$ for the orthogonal projection of $v\otimes e_j$
to that line. The adjoint of $D_j$ on the full tensor
space sends $s\otimes v$ to $s\otimes v\otimes e_j$.
The adjoint of $D_j$ restricted to the branching
summand is obtained by projecting this vector, so it
sends $s\otimes v$ to $s\otimes h$. Consequently
$D_j$ identifies the summand with $S^\mu\otimes v$ by
a map whose singular values are all $\|h\|$.
The quotient inner product is therefore the smaller
tabloid form multiplied by $\|h\|^{-2}$.

We compute the projection using the operator
\[
 \Omega=\sum_{i,h=1}^d E_{ih}\otimes E_{hi}
 \quad\text{on }V_\mu\otimes W,
\]
where $E_{ih}$ are the matrix units acting in the indicated
representations. The operator is self-adjoint, using
$E_{ih}^*=E_{hi}$, and equals half the tensor Casimir minus
half the sum of the factor Casimirs. Indeed, expanding the
diagonal Casimir $\sum_{i,h}E_{ih}E_{hi}$ gives two cross
terms, both equal to $\Omega$. On a highest weight vector
of weight $\nu$, the Casimir has eigenvalue
\[
 C(\nu)=\sum_i\nu_i^2+\sum_{i<h}(\nu_i-\nu_h)
       =\sum_i\nu_i(\nu_i+d+1-2i),
\]
because the commutators $[E_{ih},E_{hi}]$ contribute
$\nu_i-\nu_h$ for $i<h$. Thus $\Omega$ commutes with the
diagonal action and on each Pieri summand of highest
weight $\mu+\epsilon_i$ its eigenvalue is
$\big(C(\mu+\epsilon_i)-C(\mu)-d\big)/2
=u_i:=\mu_i+1-i$. The possible $u_i$ are distinct.

Let $R_{ba}(z)$ be the entries of $(z-\Omega)^{-1}$ in the
last slot and set $r_j(z)=\langle v,R_{jj}(z)v\rangle$,
with the inner product linear in its second variable.
The resolvent commutes with the diagonal action, hence
\[
 [E_{ih},R_{ba}]=\delta_{ha}R_{bi}-\delta_{bi}R_{ha}.
\]
Taking the $jj$ entry of $(z-\Omega)R=1$ and evaluating
on $v$ gives
\[
 (z-\mu_j+j-1)r_j=1+\sum_{i<j}r_i .
\]
For $i>j$, the expectation of $E_{ij}R_{ij}$ vanishes
because $E_{ji}v=0$. For $i<j$, commuting $E_{ij}$ past
$R_{ij}$ gives $r_i-r_j$ because $E_{ij}v=0$.
If $s_j=1+\sum_{i\le j}r_i$, the recurrence gives
$s_j=s_{j-1}(z-u_j+1)/(z-u_j)$, starting with $s_0=1$.
Thus
\[
 r_j(z)=\frac{1}{z-u_j}
          \prod_{i<j}\frac{z-u_i+1}{z-u_i}.
\]
The residue at $u_j$ is the required squared projection
norm. The projection is into the highest weight line
because $v\otimes e_j$ has weight $\lambda$. Since
$u_i-u_j=x_i(\lambda)-x_j(\lambda)+1$, the residue is
\[
 \prod_{i<j}\frac{x_i(\lambda)-x_j(\lambda)}
                    {x_i(\lambda)-x_j(\lambda)+1}.
\]
Its inverse is the branching scalar used in
Lemma~\ref{lem:gram}.

\section{A compactness reduction}
\label{app:compactness}

Fix a number field $K$. We give another reduction of
Theorem~\ref{thm:main} to Proposition~\ref{prop:git}.
Use the Euclidean norm of the underlying $\Z$-lattice
given by summing the squared norms over all embeddings.
For a Hermitian lattice $L$ of rank $d$ over $\OO$, its
covolume in this Euclidean space is
\[
 |\operatorname{disc}K|^{d/2}
                   \exp(-[K:\Q]\degar(L)).
\]
For a free lattice, the formula is the Minkowski
covolume of $\OO^d$ times the determinant norm of an
$\OO$-basis, taken over all embeddings. The factor of
two in the squared norm at a conjugate pair cancels
the factor $2^{-1}$ per complex coordinate in the usual
Minkowski covolume. In general, take a free sublattice of
finite index. The index multiplies its covolume and
subtracts its normalized logarithm from the degree
relative to $L$, giving the same formula.

If $L$ is semistable of degree zero, the saturation of
$\OO v$ has nonpositive degree for every $0\ne v\in L$.
The line degree formula then gives
$\sum_\sigma\log\|v\|_\sigma\ge0$, since the index term
is nonnegative. By the arithmetic--geometric mean
inequality, the shortest vector has length at least
$\sqrt{[K:\Q]}$. Mahler's compactness theorem
\cite[Chapter V]{Cassels} therefore gives, along a
subsequence of such lattices, $\Z$-bases in which the
Gram matrices converge to a positive definite matrix.

To recover the $\OO$-structure, fix a primitive integral
element $\theta$ of $K$. Multiplication by $\theta$ has
operator norm bounded by $\max_\sigma|\sigma(\theta)|$.
Since the Gram matrices lie in a compact subset of the
positive definite cone, the integer matrices for
multiplication by $\theta$ have bounded entries.
Passing to a subsequence makes that matrix constant.
All the $\OO$-actions now agree, since each element of
$K$ is a rational polynomial in $\theta$. On the real
span the limiting form still satisfies that the adjoint
of multiplication by $u\in K\otimes_\Q\mathbb R$ is
multiplication by its componentwise conjugate. This is
a closed identity on the Gram matrix. It makes the
idempotent summands for the real embeddings and complex
pairs orthogonal, and makes the complex structure in
each complex summand orthogonal. These summands thus
give Hermitian metrics on the fixed projective module
with the chosen convention for the squared norm.
The degree and semistability inequalities pass to the
limit by continuity of the metric on each fixed sublattice.

Comparison of the metrics by factors $e^{\pm\epsilon}$
compares all sublattice slopes up to $\epsilon$
simultaneously, so maximal slope is continuous. Stability
is open among degree-zero lattices. In fact there are
finitely many saturated sublattices of any bounded-below
slope. The covolume formula bounds their covolumes,
and each such sublattice is also saturated over $\Z$.
Its primitive integral exterior vector in the
appropriate exterior power of the underlying
$\Z$-lattice has norm equal to that covolume, and
there are finitely many bounded-norm vectors in each
of these exterior powers. Thus for a stable lattice the
slopes of proper sublattices have a strictly negative
upper bound, which persists under small perturbations.

Suppose the tensor product of semistable lattices fails
to be semistable, and choose ranks with minimal sum
for which this occurs over $K$. By rescaling, take
both factors of degree zero. For these ranks
$\mmax(E\otimes F)$ attains a positive maximum on
the pairs of semistable degree-zero lattices, by the
compactness and continuity just proved. The tensor
metrics vary continuously in each pair in the surviving
integral bases. At such a maximum both factors are
stable. Indeed, a proper slope-zero sublattice of a
semistable factor and its quotient are semistable of
slope zero. Their tensors with the other factor are
semistable by minimality of the rank sum. They form
the two grades of a saturated filtration with the
quotient metrics, which forces semistability of the
full tensor by \eqref{eq:filtered-degree}.

Fix a saturated sublattice $V$ of rank $r$ attaining
the maximal slope of the maximizing tensor product.
At an embedding $\sigma$, vary the norms on $E$ by
$\|z\|_t=\|\exp(tA)z\|$, where $A$ is traceless
Hermitian at a complex embedding and real symmetric
at a real embedding. Vary the conjugate embedding
conjugately. The determinant norms keep their value
and the metrics stay stable for small $|t|$.
Keeping the integral sublattice $V$ fixed, its slope
has a local maximum at zero.
Let $\Pi$ be the orthogonal projection onto $V_\sigma$
and let $v_1,\ldots,v_r$ be an orthonormal basis there.
The derivative at zero of the log determinant of their
Gram matrix under the variation is
\[
  2\sum_{\ell=1}^r
     \langle v_\ell,(A\otimes I)v_\ell\rangle
  =2\operatorname{tr}\!\bigl(A\operatorname{tr}_{F_\sigma}\Pi\bigr).
\]
At a conjugate pair the two equal embedding
contributions add. In every allowed direction,
stationarity gives
$\operatorname{tr}(A\operatorname{tr}_{F_\sigma}\Pi)=0$.
The partial trace is
Hermitian (real symmetric in the real case), and its
trace is $r$, so it equals $(r/\rk E)I$. The
same argument for $F$ gives
$\operatorname{tr}_{E_\sigma}\Pi=(r/\rk F)I$.
At a real embedding these identities extend to the
complexification.

Over $\C$ at $\sigma$, take a nonzero Pl\"ucker vector
$w$ for $V$. For any pair of traceless Hermitian
operators $A,B$ on the two factors, the function
$t\mapsto\|(\exp(tA)\otimes\exp(tB))\cdot w\|^2$,
with the action on the exterior power, is a sum of
real exponentials with nonnegative coefficients.
This follows by expanding $w$ in a tensor exterior
basis of eigenvectors. Its derivative at zero is zero
by the two partial trace identities, so convexity
makes its value at zero minimal. By polar
decomposition every special linear element is a
unitary element times such a Hermitian exponential,
and unitary elements preserve the norm. Thus the
entire orbit of $w$ has norm at least $\|w\|$.
This is the norm minimization argument of Kempf
and Ness~\cite{KN}. Geometric instability over
$\overline K$ would give a one-parameter subgroup
sending $w$ to zero, also after extending $\sigma$
to $\overline K$. Hence the Pl\"ucker point is
geometrically semistable. Proposition~\ref{prop:git}
now gives $\muar(V)\le0$, contradicting the positive
maximum. This gives tensor semistability for the
fixed $K$, and the Harder--Narasimhan argument in
Section~\ref{sec:reduction} gives \eqref{eq:main-additivity}.

\section*{Declaration of AI use}
OpenAI's ChatGPT assisted in developing and checking the mathematical
arguments, searching the literature, and drafting and revising the
manuscript. The author takes responsibility for the contents of the
manuscript.

\end{document}